\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage{longtable,array,calc}
\usepackage{caption}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}

\title[Periodic timetabling at bounded cover and tree-depth]{Periodic timetabling is in XP for vertex cover and for tree-depth}
\author{Philip Youssef}
\urladdr{https://orcid.org/0009-0006-8507-2282}
\date{3 January 2027 (version 2)}

\begin{document}

\begin{abstract}
The periodic event scheduling problem chooses repeating arrival and departure times subject to bounds on elapsed travel, transfer or separation times. Lindner and Reisch (2022) ask, in Section 4.2.2 of their paper, whether feasibility and optimization are polynomial for a fixed number of vertices covering every activity. We give affirmative algorithms running in $L^{O(k)}$ for cover size $k$ and $L^{O(2^d)}$ for the more general parameter tree-depth $d$, where $L$ is the binary input length. A common period may be exponentially large. Under the sparse exponential-time hypothesis, the exponents cannot be reduced to $o(k)$ or $o(2^d)$, even with an arbitrary parameter-dependent multiplier. We obtain the upper bounds by encoding the phases on a boundary using short pieces of one tight spanning tree. The lower bounds already hold for simple bipartite event graphs. The tree-depth dynamic program is stated with its correctness argument and a sharp bound on its search length.
\end{abstract}

\maketitle

\section{Problem and prior work}

An activity \(a=ij\) has integer bounds \(0\le l_a<T\) and \(u_a\ge l_a\), and nonnegative rational weight \(w_a\). The common positive integer period is \(T\). Event phases \(\pi_i\in[0,T)\) are initially allowed to be real. Each activity needs a duration \[l_a\le x_a\le u_a,\qquad x_a\equiv \pi_j-\pi_i\pmod T.\] Minimize \(\sum w_a x_a\) or just decide feasibility. At fixed phases the best duration is \(l_a+[\pi_j-\pi_i-l_a]_T\) if this is at most \(u_a\). Here brackets give the representative in \([0,T)\). Parallel activities are allowed. Self-loops are independently checked, costed and removed: in the optimisation version a self-loop contributes \(w_a\) times the least multiple of \(T\) in \([l_a,u_a]\). All graph parameters use the underlying undirected simple graph.

Lindner and Reisch \cite[Theorem~4.23]{LR} prove W{[}1{]}-hardness for vertex cover. Their treewidth algorithms have dependence on the numeric period. They explicitly leave open membership in XP for vertex cover, meaning polynomial time for each fixed bound, with exponent allowed to depend on that bound. The optimal tight tree is classical. Lindner and Reisch \cite[proof~of~Lemma~2.8,~item~2]{LR} explicitly credit Nachtigall's 1998 thesis \cite{Nachtigall}. Nachtigall and Opitz \cite[``Extreme~Points~and~Spanning~Tree~Structures'']{NO} give the vertex characterization and credit \cite{Nachtigall}. See also \cite[Theorem~3.7~and~Observation~4.19]{BLM}. We follow those published attributions and give the short proof we need here. Our contribution is the restriction of the search to short tree links and the use of one common optimal witness across the boundary tables. Different periods as studied in \cite{vLL} are outside this theorem.

The same graph parameters occur in Binary CSP \cite{BGP}, which allows arbitrary explicit relations. A periodic activity is a special binary constraint, but materializing a phase domain of size \(T\) or its relation tables need not take polynomial time in the bit length. Conversely, hardness for arbitrary tables need not hold for intervals modulo \(T\). Fichte et al.~\cite{Fichte} study a different optimization problem, keeping as many ordinary difference constraints as possible. Their fixed-parameter algorithm combines vertex cover with a bound on coefficient magnitude. Here we keep every activity, impose periodicity and charge only for the bits of the numeric data.

\section{A tree of tight bounds}

Consider a connected component and anchor one event at zero. If the component is feasible, some optimum exists, as the bounded duration box meets closed cycle-congruence conditions and every feasible duration vector defines phases by propagation. Alternatively there are finitely many integer wraps for representatives in \([0,T)\). Take an optimal solution and keep its wraps fixed in \[x_a=y_j-y_i+z_aT.\] Allow the potentials \(y\) to vary on the real line with the anchor fixed. The associated linear program is bounded in potentials since each edge bounds a difference and the graph is connected. Every feasible potential vector reduces to valid phases modulo \(T\). Therefore some optimal vertex of this linear program is globally optimal.

At a vertex the arcs attaining either bound connect all events. Otherwise a tight component disjoint from the anchor could move slightly in both directions without leaving feasibility. Choose a spanning tree of tight arcs. On every tree path the phase difference is the signed sum of lower or upper bounds modulo \(T\). In particular all phases of this witness are integral. The tree can depend on the optimum and need never be constructed explicitly.

\section{Vertex cover}

Let a cover \(C\) of \(k\) vertices touch every edge, and first suppose the graph is connected and nontrivial. Anchor a cover vertex. In the tight spanning tree take the minimal subtree containing \(C\). Its non-cover vertices have degree at least two and are independent. Consequently it contains at most \(k-1\) such vertices and at most \(2k-2\) edges. For \(k=1\) the anchor alone suffices.

Enumerate trees of signed bound choices with at most \(2k-2\) edges and propagate cover phases. Equivalently, each pair of cover vertices can use direct tight arcs or two-arc paths through one outside vertex. These links connect the cover and hence contain a tree of \(k-1\) links. Enumerating the links overcounts harmlessly. For each cover assignment, check the internal activities and choose each remaining event independently. It suffices to test positions making any one incident activity tight, since the optimum witness has such an arc at every outside vertex. At all candidate positions use the actual least feasible durations and reject any violation.

This costs \(L^{O(k)}\) including guessing a cover by enumeration. It works separately on components and isolated vertices. It does not enumerate a period's worth of times.

\section{Extending to tree-depth without losing a factor in the exponent}

A rooted forest of height \(d\), counting vertices, witnesses tree-depth at most \(d\) if every graph edge links an ancestor to a descendant. Work on one connected component. A decomposition can be supplied or found in \(L^{O(d)}\) by trying a root, deleting it and recursing independently on the resulting components. A graph of tree-depth at most \(s\) has no simple path with more than \(2^s-1\) vertices. Removing its root splits any path through the root into at most two paths of depth at most \(s-1\), proving this by induction.

For a node \(v\) let \(B=(b_1,\ldots,b_h=v)\) be the root-to-node chain. We need a short list of phase assignments on \(B\) containing the restriction of one common optimal witness. Anchor \(b_1\). In the tight tree, connect two members of \(B\) whenever the path between them has no other member of \(B\) inside it. The resulting graph on \(B\) is connected. Take a tree of these links and orient it away from \(b_1\).

\textbf{Depth charge.} The link directed into \(b_j\), \(j\ge2\), contains at most \(2^{d-j}\) original edges. Indeed, if there are internal vertices, they are connected after deleting \(B\) and hence lie in one subtree branching away from \(B\) or below its end. To have an edge to \(b_j\) without passing through another chain vertex, that subtree must start strictly below \(b_j\). It has height at most \(d-j\). The internal vertices form a simple path inside that subtree, so the path bound gives at most \(2^{d-j}-1\) of them and at most \(2^{d-j}-2\) edges between them. Adding the two endpoint edges gives \(2^{d-j}\). A direct link satisfies the bound as well.

Thus the sum of link lengths is at most \[\sum_{j=2}^{h}2^{d-j}=2^{d-1}-2^{d-h}.\] This sum charges repeated edges too. It avoids paying the maximum path length independently at every depth.

\textbf{All charges can be sharp at once.} Take a chain \(b_1,\ldots,b_d\). Give each \(b_j\) with \(2\le j\le d\) its own extra child subtree, a complete binary tree of height \(d-j\), empty at \(j=d\). Use a single path as the graph. Start at \(b_1\). At step \(j\) traverse the extra tree of \(b_j\) in symmetric order (left, root, right) and then visit \(b_j\). Consecutive vertices of a symmetric traversal are comparable by ancestry, and both ends of each traversal are descendants of the two adjacent chain vertices. Hence the decomposition is valid. Fix every duration to zero to force this one tight spanning tree. The link into \(b_j\) uses exactly \(2^{d-j}\) edges. The path contains \(2^{d-1}\) vertices, too many for depth \(d-1\). Thus even a minimum-height decomposition can attain every charge. This concerns the lengths in the enumeration, not a lower bound on the time of all algorithms.

For each chain enumerate rooted link trees and, for the link entering \(b_j\), all signed endpoint sums of the permitted length. Propagate from zero. There are at most \(h^{O(h)}\) choices for the tree and at most \((1+4|A|)^{2^{d-1}-2^{d-h}}\) choices for the sums, allowing padding. Restricting to actual simple paths with interiors disjoint from the chain only reduces the list. Call the resulting assignments \(S_v\).

\textbf{The chain tables.} Process the nodes of the decomposition from the leaves upward. The ends of an arc are comparable, so each arc has a unique deeper endpoint and is charged there once. For a node \(v\) with chain \(B=(b_1,\ldots,b_h=v)\) and an assignment \(\sigma\in S_v\) set \[D_v(\sigma)=c_v(\sigma)+\sum_{u\ \text{child of}\ v}\ \min\{D_u(\tau):\tau\in S_u,\ \tau\ \text{extends}\ \sigma\},\] where \(c_v(\sigma)\) is the weighted cost of the arcs with deeper endpoint \(v\) at the phases of \(\sigma\), taking for each the least feasible duration. The entry is infinite when one of those arcs is infeasible or some child has no finite extending entry. The chain of a child is \(B\) with one vertex appended, so extension just means agreeing on the first \(h\) coordinates. The component's answer is the least \(D_{b_1}(\sigma)\), and the instance's answer adds the components.

\textbf{No entry is too small.} By induction from the leaves, a finite \(D_v(\sigma)\) is the cost of actual phases on \(B\) and on all vertices below \(v\), agreeing with \(\sigma\), summed over the arcs charged at \(v\) or below. The arcs charged in the subtree of a child \(u\) touch only that subtree and \(B\). Phases chosen for different children therefore share no arc and agree with \(\sigma\) on \(B\), so they combine. At the root this gives a feasible timetable of the component with that cost.

\textbf{The optimum is reached.} Let \(y\) be the phases of the one tight-tree optimum fixed above, anchored at zero on the root \(b_1\) of the decomposition. For every node \(v\) the restriction \(y_v\) of \(y\) to its chain lies in \(S_v\). Indeed the tree of links built above propagates \(y_v\) from \(b_1\), and the link into \(b_j\) is a signed sum of at most \(2^{d-j}\) tight bounds. The same \(y\) is used at every node, so the restriction at a child extends the one at its parent. By induction from the leaves, \(D_v(y_v)\) is at most the cost of \(y\) on the arcs charged at \(v\) or below. At the root this is the optimum. Hence the least root entry equals the optimum, and every root entry is infinite when the component is infeasible.

An entry away from \(y_v\) can exceed the best completion of that entry, because the lists are only guaranteed to contain the witness. The two paragraphs above do not need more. Table sizes are \(|S_v|=L^{O(2^d)}\) and even quadratic joins keep the running time \(L^{O(2^d)}\). Only binary modular arithmetic and weighted sums are needed.

\textbf{Checks of this half.} The sharp depth charge, the recurrence and the two correctness paragraphs below have not been refereed independently. Implementations written during review, which are not part of the deposited code, agreed with exact solvers, one of which eliminates phases by the generalized Chinese remainder theorem and uses no decomposition at all. We tested the depth charge on 49,731 links in the ancestor closures of 873 rooted trees. The simultaneous equalities were checked through depth 14.

\section{Why the exponents are necessary}

We assume the sparse exponential-time hypothesis, in the form that for some \(c,\eta>0\) no algorithm solves all three-literal CNF formulas on \(n\) variables and at most \(cn\) clauses in time \(O(2^{\eta n})\). See \cite{IPZ} for sparsification background; by their sparsification lemma the sparse hypothesis is equivalent to the exponential-time hypothesis itself, so it is not an extra assumption. We give the reduction because hardness at bounded treewidth alone would not yield these exponents.

For \(m\ge1\) clauses use period \(T=7^m\). Split variables into \(s\) nearly equal groups and clauses into \(s\) nearly equal groups. Create a path of \(2s\) activities and one closing constraint between its endpoints. At first, allow finite lists of phase differences.

\begin{itemize}
\tightlist
\item
  For each variable group, list the numbers with \(m\) base-seven digits obtained by assigning its variables. Digit \(j\) counts the satisfied literal occurrences of clause \(j\) contributed by this group.
\item
  For each clause group, list every choice of digits \(0,1,2\) in its positions with zeros elsewhere.
\item
  Require the endpoint difference in the forward path direction to have all digits equal to three.
\end{itemize}

There is no carry or wrap because the total in each digit is at most five. A clause's digit can reach three exactly when at least one occurrence is satisfied. Thus feasibility is equivalent to satisfiability.

A sorted list \(0\le c_1<\cdots<c_r<T\) is imposed by the interval \([c_1,c_r]\) together with \([c_i,c_{i-1}+T]\) for \(2\le i\le r\) on parallel activities, the circular gap construction of \cite[\S4.2]{LR}, which Lindner and Reisch in turn credit to Liebchen and Möhring \cite[\S3.3]{LM}. Each excludes one open gap. Replace each resulting activity by a two-edge path through its own new vertex, fixing the first duration at zero and keeping the second interval. This yields a simple bipartite graph. All old vertices form a cover of size \(2s+1\). The old cycle has a depth decomposition of height at most \(1+\lceil\log_2(2s+1)\rceil\) by removing one vertex and bisecting the remaining path recursively. The old endpoints of each replaced edge are comparable, so place the new vertex below the deeper endpoint. The new depth is at most one larger.

The bit length and construction time are \(\operatorname{poly}(n,s)2^{O(n/s)}\), since the largest lists have at most \(2^{\lceil n/s\rceil}\) or \(3^{\lceil m/s\rceil}\) elements. Therefore an algorithm of time \(f(k)L^{o(k)}\) or \(f(d)L^{o(2^d)}\) would contradict the stated hypothesis. To see this, choose \(s\) a sufficiently large constant. The respective exponents are \(o(s)\) uniformly over parameters at most the displayed bounds, by maximizing over smaller values as well. The parameter multiplier is then constant in \(n\). Both construction and solution fit below the forbidden exponential rate. The same lower bound applies to optimization that reports infeasibility.

\section{Audit and scope}

Python independently compares both algorithms with full period-grid enumeration on 480 small connected instances, including 30 infeasible cases. It tests every nonempty list for periods two through eight and 119 packed Boolean examples, 19 unsatisfiable. A 102-event instance with period \(10^{15}+37\) reaches all 200 lower bounds without enumerating that period. The large-period case checks arithmetic and search behavior on a constructed instance. Lean checks the modular gap encoding, recognition of a sorted list by the gap tests, and the exact total of the sharp per-link budget \(2^{d-j}\) used by the programs.

An additional two-event regression uses period seven and oppositely oriented arcs with duration windows \([0,4]\) and \([1,6]\), of weights one and two. The unique optimal phase difference is four, requiring the first upper endpoint. Pruning non-cover leaves in 31,215 tree and cover pairs also checks the subtree size bounds through seven vertices.

These are structural complexity guarantees. Neither algorithm is expected to outperform mature optimization software on an arbitrary railway network. Feasibility here concerns the specified activity graph. Crew schedules, routing choices and uncertainty would require additional modeling.

\section*{Methodology statement}
This paper is primarily the work of AI systems. OpenAI Codex selected the problem from the literature, found the result, wrote the proofs, the scripts and the Lean file, drafted the text, and reviewed the draft with separate agents. Anthropic's Claude Code then assessed the paper independently. It obtained the open-access journal version of Lindner and Reisch and confirmed the open question and the Nachtigall attribution verbatim, reimplemented both algorithms from the prose and matched them against brute force and a SAT solver, and tested that the sharp depth charge is not loose. It found no mathematical error. It did find that the reference list numbered two different items 4, so that five citations in the rendered paper pointed at the wrong works, including the Nachtigall credit; that the abstract addressed a revision no reader could see; that checks were credited to code that is not deposited; and that the gap construction needed its own source credited. All are corrected above. Version 2 repairs a misprint of the name of Möhring, and a place where part of the term W[1]-hardness was set as a citation. No statement or proof has changed. Claude Code repeated the literature search and prepared the present version. Philip Youssef directed the project and is responsible for the submission. At the time of submission no human has checked the proofs in detail. An earlier draft was posted at \url{https://github.com/phyous/math} on 2 January 2027, and this version replaces it.

\end{document}